\documentclass[12pt,reqno,a4paper]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=2.35cm,headsep=16pt]{geometry}
\usepackage{amsmath,amssymb}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Embedding superreflexive Banach spaces into superreflexive spaces with a Schauder basis},
            pdfsubject={Working draft for review}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\numberwithin{equation}{section}
\newcommand{\N}{\mathbb N}
\newcommand{\K}{\mathbb K}
\newcommand{\D}{\mathcal D}
\newcommand{\Id}{\mathrm{Id}}
\newcommand{\norm}[1]{\left\lVert #1\right\rVert}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}

\begin{document}

\title[Superreflexive spaces with a Schauder basis]
{Embedding superreflexive Banach spaces into superreflexive spaces with a Schauder basis}
\author{Samir Hamad}
\email{hamad@math.uni-kiel.de}
\date{21 December 2026}

\begin{abstract}
We show that every separable superreflexive Banach space $X$ embeds
isomorphically into a superreflexive Banach space with a Schauder basis.
If $X\ne\{0\}$, the space containing $X$ can be taken to be a quotient
of $\ell_p(X)$ for some $1<p\leq 2$. To this end, for $q=p/(p-1)$ we
construct a closed subspace $Z$ of $\ell_q(X^*)$ with a Schauder basis
and a bounded linear surjection from $Z$ onto $X^*$.
\end{abstract}

\maketitle

\section{Introduction}

Throughout the paper all Banach spaces are over the same scalar field
$\K$, which may be either $\mathbb R$ or $\mathbb C$. By an embedding we
mean a linear isomorphism onto a closed subspace.

Zippin \cite{Zippin} proved that every separable reflexive Banach space
embeds into a reflexive Banach space with a Schauder basis. The corresponding
question for superreflexive spaces goes back to Prus \cite{Prus}. It was
also asked by Odell and Schlumprecht \cite[Problem~2.16]{OS} and, more
recently, by Schlumprecht \cite[Problem~5.4]{Schlumprecht}. In both
formulations one may ask for a finite-dimensional decomposition in place
of a basis.

Every separable superreflexive space with the bounded approximation
property embeds as a complemented subspace
of a superreflexive space with a Schauder basis, as recorded in
\cite[p.~57, proof of Theorem~2.24]{HMVZ}. Conversely, every complemented
subspace of a space with a Schauder basis has the bounded approximation
property. We will prove the following result without any approximation
hypothesis.

\begin{theorem}\label{thm:embedding}
Every separable superreflexive Banach space $X$ embeds into a
superreflexive Banach space $Y$ with a Schauder basis. If $X\ne\{0\}$,
we can take $Y$ to be a quotient of $\ell_p(X)$ for some $1<p\leq 2$.
\end{theorem}

We shall prove a quotient result and apply it to $X^*$. To explain the
construction, let $V$ denote the space onto which we want to map.
For suitable finite-dimensional subspaces $E_n$ of $V$ we consider the
norm
\[
  \left(\norm{\sum_n u_n}^{q}+\sum_n\|u_n\|^{q}\right)^{1/q},
  \qquad u_n\in E_n,
\]
on finitely supported sequences. The first term makes summation continuous.
The second term allows us to estimate a partial sum if we can separate it
from the tail after omitting just the next summand. To obtain surjectivity
we have to write each $v\in V$ as a convergent sum of such $u_n$ with
$\sum_n\|u_n\|^q<\infty$. We do this by taking differences of almost
minimal representatives of $v$ in successive finite-dimensional quotients.

The choice of the spaces $E_n$ gives us no control over their basis
constants. We will use sums over dyadic intervals to replace each $E_n$
by a larger finite-dimensional space with a suitable basis, keeping the
whole construction inside $\ell_q(V)$.

\section{Representatives in finite-dimensional quotients}

Let $V$ be an infinite-dimensional separable superreflexive space.
By the renorming theorems of Enflo \cite{Enflo} and Pisier \cite{Pisier}
we can fix an equivalent norm on $V$, a number $2\leq q<\infty$ and a
constant $c>0$ such that
\begin{equation}\label{eq:convexity}
 \norm{\frac{v+w}{2}}^q+c\|v-w\|^q
 \leq \frac{\|v\|^q+\|w\|^q}{2}\qquad (v,w\in V).
\end{equation}
See also \cite[Theorems~3.37 and~4.1]{Notes}. In this section we use
this norm on $V$ and the corresponding dual norm on $V^*$.

\begin{lemma}\label{lem:decomposition}
There exist nonzero finite-dimensional subspaces $E_n$ of $V$ and a
constant $A<\infty$ satisfying the following two conditions.
\begin{enumerate}
\item For every finitely supported sequence $(u_n)$ with $u_n\in E_n$ and
every $m\in\N$ we have
\begin{equation}\label{eq:cut}
 \norm{\sum_{n=1}^m u_n}
 \leq 2\left(\norm{\sum_n u_n}+\|u_{m+1}\|\right).
\end{equation}
\item For each $v\in V$ there are $u_n\in E_n$ such that
\begin{equation}\label{eq:representation}
 v=\sum_{n=1}^\infty u_n \quad\text{in norm},\qquad
 \sum_{n=1}^\infty\|u_n\|^q\leq A\|v\|^q.
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
Put $F_0=\{0\}\subset V^*$, $G_0=\{0\}\subset V$ and $\varepsilon_n=2^{-n}$
for $n\geq 1$. We construct increasing sequences of finite-dimensional
spaces $F_n\subset V^*$ and $G_n\subset V$. Since $V$ is separable and
reflexive, $V^*$ is separable. Fix a dense sequence $(f_n)$ in $V^*$.

Given $F_{n-1}$ and $G_{n-1}$, choose $F_n$ with $F_{n-1}\subsetneq F_n$
and $f_n\in F_n$ so that
\begin{equation}\label{eq:norming}
 \|w\|\leq 2\|r_nw\|\quad(w\in G_{n-1}),\qquad
 r_n\colon V\longrightarrow F_n^*,\quad (r_nv)(f)=f(v).
\end{equation}
For this it suffices to include a norming functional of norm one for
each vector of a finite $1/2$-net of the unit sphere of $G_{n-1}$.
We write $r_0=0$.

By the Hahn--Banach theorem and reflexivity, each $a\in F_n^*$ has a
representative $w\in V$ with $r_nw=a$ and $\|w\|=\|a\|$. We choose $G_n$
containing $G_{n-1}$ so that for every $a\in F_n^*$ there is $w\in G_n$
with
\begin{equation}\label{eq:lift}
 r_nw=a,\qquad \|w\|^q\leq (1+\varepsilon_n)\|a\|^q.
\end{equation}
Indeed, fix $0<\eta<1$ with $(1-\eta)^{-q}\leq1+\varepsilon_n$ and
adjoin to $G_{n-1}$ norm-one representatives of a finite $\eta$-net of
the unit sphere of $F_n^*$. For $a\ne0$, approximate $a/\|a\|$ by an
element of the net and multiply its representative by $\|a\|$. The
remainder in $F_n^*$ has norm at most $\eta\|a\|$. Repeating this
procedure on the successive remainders gives a series in $G_n$ whose
sum represents $a$ and whose sum of norms is at most $\|a\|/(1-\eta)$.
This proves \eqref{eq:lift}.

Set
\[
 E_n=G_n\cap\ker r_{n-1}.
\]
Since $r_n(G_n)=F_n^*$ and $F_{n-1}$ is a proper subspace of $F_n$,
we have $E_n\ne\{0\}$. For a sequence as in (1), the sum
$s_m=\sum_{n=1}^m u_n$ belongs to $G_m$, whereas $r_{m+1}u_n=0$ for
$n\geq m+2$. Thus
\[
 \|s_m\|\leq 2\|r_{m+1}s_m\|
 =2\norm{r_{m+1}\left(\sum_n u_n-u_{m+1}\right)},
\]
which proves \eqref{eq:cut}.

Now fix $v\in V$. Put $v_0=0$, $\varepsilon_0=0$ and
$a_n=\|r_nv\|^q$ for $n\geq0$. By the density of $\bigcup_n F_n$ in
$V^*$ we have $a_n\uparrow\|v\|^q$. Choose $v_n\in G_n$ by
\eqref{eq:lift} so that
\[
 r_nv_n=r_nv,\qquad \|v_n\|^q\leq(1+\varepsilon_n)a_n .
\]
Since $r_n((v_n+v)/2)=r_nv$, we have $\|(v_n+v)/2\|^q\geq a_n$.
Consequently \eqref{eq:convexity} gives
\[
 2c\|v_n-v\|^q\leq \|v\|^q-a_n+\varepsilon_n a_n
 \longrightarrow 0.
\]
Let $u_n=v_n-v_{n-1}$. Then $u_n\in E_n$ and $\sum_n u_n=v$.
The point is that the midpoint of $v_n$ and $v_{n-1}$ still agrees
with $v$ on $F_{n-1}$. Applying \eqref{eq:convexity} once more yields
\begin{align*}
 2c\|u_n\|^q
 &\leq \|v_n\|^q+\|v_{n-1}\|^q-2a_{n-1}\\
 &\leq a_n-a_{n-1}+\varepsilon_n a_n+\varepsilon_{n-1}a_{n-1}.
\end{align*}
Summing over $n$ gives \eqref{eq:representation} with $A=3/(2c)$.
\end{proof}

\section{A finite-dimensional construction}

Fix $2\leq q<\infty$. Our aim is to distribute a vector $x\in E$
equally among a large number of copies of $E$. We will recover $x$ by
adding up the entries and multiplying the sum by a scalar. To control
the partial sums of the basis we will also have to take into account
sums over shorter intervals.

\begin{lemma}\label{lem:finite}
There is a constant $K=K(q)$ such that for every nonzero
finite-dimensional Banach space $E$ there are a finite-dimensional
space $W$ and linear operators
\[
 J\colon E\longrightarrow W,\qquad R\colon W\longrightarrow E
\]
with the following properties.
\begin{enumerate}
\item $W$ is linearly isometric to a subspace of a finite $\ell_q$-sum
of copies of $E$.
\item $RJ=\Id_E$, $\|R\|\leq1$ and $\|J\|\leq K$.
\item $W$ has a basis with basis constant at most $K$.
\end{enumerate}
\end{lemma}

\begin{proof}
Write $d=\dim E$ and fix a linear isomorphism $T\colon E\to\ell_q^d$.
After multiplying $T$ by a scalar we may assume that
\[
 \|x\|\leq |x|:=\|Tx\|_{\ell_q^d}\leq D\|x\|
 \qquad (x\in E).
\]
Choose $N=2^m$ so large that $DN^{1/q-3/4}\leq1$. For $0\leq s\leq m$
let $\D_s$ consist of the intervals
\[
 \{k2^s+1,\ldots,(k+1)2^s\},\qquad 0\leq k<N/2^s.
\]
For $z=(z_j)_{j=1}^N\in E^N$ put
\[
 A_s(z)=\left(\sum_{I\in\D_s}
   \left(2^{-s/4}\norm{\sum_{j\in I}z_j}\right)^q\right)^{1/q}.
\]
We equip $W=E^N$ with the norm
\begin{equation}\label{eq:finite}
 \|z\|_W^q=\sum_{j=1}^N |z_j|^q+\sum_{s=0}^m A_s(z)^q .
\end{equation}
The first term will be used when a partial sum ends within one copy
of $E$. The second will allow us to stop at the end of any copy.
To see (1), fix $e\in E$ of norm one. The map with coordinates
$(Tz_j)_i e$ for $1\leq j\leq N$, $1\leq i\leq d$, and
$2^{-s/4}\sum_{j\in I}z_j$ for $I\in\D_s$, $0\leq s\leq m$, is the
desired isometry.

Define
\[
 Jx=N^{-3/4}(x,\ldots,x),\qquad
 Rz=N^{-1/4}\sum_{j=1}^N z_j .
\]
Then $RJ=\Id_E$ and $\|Rz\|=A_m(z)\leq\|z\|_W$. For $x\in E$ we have
\[
 A_s(Jx)^q=\frac{N}{2^s}
 \left(\frac{2^s}{N}\right)^{3q/4}\|x\|^q
 =2^{-(m-s)(3q/4-1)}\|x\|^q.
\]
Since $3q/4-1>0$, our choice of $N$ gives
\[
 \|Jx\|_W^q
 \leq N^{1-3q/4}|x|^q+
      \sum_{h=0}^\infty 2^{-h(3q/4-1)}\|x\|^q
 \leq \left(1+\sum_{h=0}^\infty 2^{-h(3q/4-1)}\right)\|x\|^q .
\]

Let $(e_i)_{i=1}^d$ denote the unit vector basis of $\ell_q^d$.
Use the basis $(T^{-1}e_i)_{i=1}^d$ in the first copy of $E$, then
in the second copy, and so on. Let $P_k$ keep the first $k$ copies of
$E$ and replace the remaining ones by zero, where $0\leq k\leq N$.
We claim that
\begin{equation}\label{eq:dyadic}
 A_s(P_kz)\leq A_s(z)+\sum_{t=0}^{s-1}2^{-(s-t)/4}A_t(z).
\end{equation}
Indeed, at most one interval $I$ in $\D_s$ meets both $\{1,\ldots,k\}$
and its complement. All other intervals together contribute at most
$A_s(z)$ to the $\ell_q$-norm. If such an $I$ exists, its intersection
with $\{1,\ldots,k\}$ is a proper initial segment of $I$. Writing the
length of this segment in binary and taking the summands in decreasing
order gives a partition of the segment into dyadic intervals, with at
most one interval $L$ of each length $2^t$, $t<s$. For each of these,
\[
 2^{-s/4}\norm{\sum_{j\in L}z_j}
 \leq 2^{-(s-t)/4}A_t(z).
\]
The triangle inequality now proves \eqref{eq:dyadic}.

Extending $A_t(z)$ by zero for $t<0$ and applying the triangle
inequality in $\ell_q$ to the translates of $(A_s(z))_{s=0}^m$, we get
\[
 \left(\sum_{s=0}^m A_s(P_kz)^q\right)^{1/q}
 \leq \left(\sum_{h=0}^\infty 2^{-h/4}\right)
       \left(\sum_{s=0}^m A_s(z)^q\right)^{1/q}.
\]
The first sum in \eqref{eq:finite} can only decrease under $P_k$.
This bounds the projections at the ends of the copies of $E$.

It remains to consider a projection ending within the $(k+1)$-st copy.
It is the sum of $P_k$ and a map sending $z$ to a vector $w$ supported
at $k+1$. Its only possibly nonzero entry $u$ satisfies
$|u|\leq |z_{k+1}|$, since $Tu$ is an initial segment of $Tz_{k+1}$.
As exactly one interval of each length contains $k+1$, we obtain
\[
 \|w\|_W^q=|u|^q+\sum_{s=0}^m 2^{-sq/4}\|u\|^q
 \leq\left(1+\sum_{s=0}^\infty 2^{-sq/4}\right)\|z\|_W^q .
\]
All bounds are independent of $E$, $D$ and $N$, as required.
\end{proof}

\section{The quotient and the embedding}

\begin{proposition}\label{prop:quotient}
Let $V$ be an infinite-dimensional separable superreflexive Banach
space. Then for some $2\leq q<\infty$ there are a closed subspace $Z$
of $\ell_q(V)$ with a Schauder basis and a bounded linear surjection
$Q\colon Z\to V$.
\end{proposition}

\begin{proof}
Use the norm and the exponent $q$ from \eqref{eq:convexity} and take
$(E_n)$ as in Lemma~\ref{lem:decomposition}. Apply Lemma~\ref{lem:finite}
to $E_n$ and denote the resulting spaces and maps by $W_n$, $J_n$
and $R_n$. On the algebraic direct sum of the $W_n$ put
\begin{equation}\label{eq:graph}
 Qz=\sum_n R_nz_n,\qquad
 \|z\|_Z^q=\|Qz\|^q+\sum_n\|z_n\|_{W_n}^q,\qquad z=(z_n).
\end{equation}
Let $Z$ be the completion. The map $Q$ extends to a contraction on $Z$.
Moreover, the map $z\mapsto (Qz,(z_n))$ identifies $Z$ isometrically
with a closed subspace of
\[
 V\oplus_q\left(\bigoplus_{n=1}^\infty W_n\right)_{\ell_q}.
\]
Each $W_n$ embeds isometrically into a finite $\ell_q$-sum of copies
of $E_n\subset V$. Using disjoint sets of coordinates, we thus obtain
a closed subspace of $\ell_q(V)$. In particular $Z$ is uniformly convex,
since \eqref{eq:convexity} passes to $\ell_q(V)$ by summation.

We concatenate the bases of $W_n$ given by Lemma~\ref{lem:finite}.
Let $S_m$ keep the first $m$ summands and put $S_0=0$. For a finitely
supported $z$, apply \eqref{eq:cut} to $u_n=R_nz_n$ to obtain
\[
 \|QS_mz\|\leq 2\big(\|Qz\|+\|R_{m+1}z_{m+1}\|\big)
 \leq4\|z\|_Z .
\]
It follows from \eqref{eq:graph} that
$\|S_mz\|_Z\leq (4^q+1)^{1/q}\|z\|_Z$. For a partial sum ending
within $W_{m+1}$ we add to $S_mz$ a vector supported at $m+1$ with
entry $Bz_{m+1}$, where $B$ is a basis projection on $W_{m+1}$. Its
norm in $Z$ is
\[
 \left(\|R_{m+1}Bz_{m+1}\|^q+\|Bz_{m+1}\|_{W_{m+1}}^q\right)^{1/q}
 \leq 2^{1/q}K\|z\|_Z .
\]
Thus all partial sum projections are uniformly bounded. They converge
strongly to the identity by density of the algebraic direct sum. This
proves that the concatenated sequence is a Schauder basis of $Z$.

We finally show that $Q$ is onto. Given $v\in V$, choose $(u_n)$ as
in \eqref{eq:representation} and put
\[
 z^{(m)}=(J_1u_1,\ldots,J_mu_m,0,\ldots).
\]
For $1\leq k<m$ we have, since $R_nJ_n=\Id_{E_n}$,
\[
 \|z^{(m)}-z^{(k)}\|_Z^q
 \leq \norm{\sum_{n=k+1}^m u_n}^{q}
       +K^q\sum_{n=k+1}^m\|u_n\|^q .
\]
Both terms tend to zero by \eqref{eq:representation}. Hence
$z^{(m)}\to z$ in $Z$ and $Qz=\lim_m\sum_{n=1}^m u_n=v$.
Furthermore, passing to the limit in \eqref{eq:graph} gives
\[
 \|z\|_Z^q=\|v\|^q+\sum_{n=1}^\infty\|J_nu_n\|_{W_n}^q
 \leq (1+K^q A)\|v\|^q.
\]
The choice of the representatives in Lemma~\ref{lem:decomposition}
need not depend linearly on $v$. Linearity of $Q$ follows directly
from \eqref{eq:graph}.

Returning to the original norm on $V$ gives an equivalent norm on
$\ell_q(V)$. The subspace remains closed, its basis remains a Schauder
basis and the surjection remains bounded.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:embedding}]
For $X=\{0\}$ take $Y=\ell_2$. If $X$ is nonzero and finite-dimensional,
take $Y=\ell_2(X)$ and embed $X$ in the first coordinate. In this case
$Y$ is isomorphic to $\ell_2$. We therefore assume that $X$ is
infinite-dimensional.

Since $X$ is separable and reflexive, $X^*$ is separable. It is also
superreflexive \cite[Theorem~3.22]{Notes}. Apply
Proposition~\ref{prop:quotient} to $V=X^*$ and let
$Q\colon Z\to X^*$ be the resulting surjection. We endow $Z$ with the
norm inherited from $\ell_q(X^*)$ for the original dual norm on $X^*$.
By the open mapping
theorem there is a constant $C$ such that $B_{X^*}\subset Q(CB_Z)$.
Writing $\kappa_X\colon X\to X^{**}$ for the canonical embedding, we get
\[
 C^{-1}\|x\|\leq\|Q^*\kappa_X x\|_{Z^*}\leq\|Q\|\|x\|
 \qquad (x\in X).
\]
Thus $Y=Z^*$ contains an isomorphic copy of $X$. Since $Z$ is
superreflexive, so is $Z^*$.

Let $(b_j)$ be the basis of $Z$ constructed above and let $(b_j^*)$ be
its biorthogonal sequence. If the closed linear span of the $b_j^*$ were
a proper subspace of $Z^*$, the Hahn--Banach theorem and reflexivity
would give a nonzero $z\in Z$ with $b_j^*(z)=0$ for every $j$, a
contradiction. The adjoints of the partial sum projections are uniformly
bounded and converge to the identity on the linear span of the $b_j^*$.
By density they converge pointwise in norm on $Z^*$. Consequently
$(b_j^*)$ is a Schauder basis of $Y$.

Finally let $p=q/(q-1)$. By reflexivity we may identify
$\ell_q(X^*)^*$ with $\ell_p(X)$. Restriction to $Z$ is a quotient map
by the Hahn--Banach theorem, so $Y$ is isometrically isomorphic to
$\ell_p(X)/Z^\perp$, where $Z^\perp$ denotes the annihilator of $Z$
in $\ell_p(X)$.
\end{proof}

\section*{Acknowledgments}

GPT-Astra 6.3 generated the entire manuscript, including the mathematical
arguments, proofs and \LaTeX{} source. The author's role was limited to providing the
prompts. The author contributed no original mathematical work or text.


\begin{thebibliography}{9}
\raggedright

\bibitem{Enflo}
P.~Enflo, \emph{Banach spaces which can be given an equivalent uniformly
convex norm}, Israel J. Math. \textbf{13} (1972), 281--288.
\doi{10.1007/BF02762802}.

\bibitem{HMVZ}
P.~H\'ajek, V.~Montesinos Santaluc\'ia, J.~Vanderwerff, and V.~Zizler,
\emph{Biorthogonal Systems in Banach Spaces}, CMS Books in Mathematics,
Springer, New York, 2008. \doi{10.1007/978-0-387-68915-9}.

\bibitem{OS}
E.~Odell and Th.~Schlumprecht, \emph{A universal reflexive space for the
class of uniformly convex Banach spaces}, Math. Ann. \textbf{335} (2006),
901--916. \doi{10.1007/s00208-006-0771-6}.
\href{https://arxiv.org/abs/math/0507509}{arXiv:math/0507509}.

\bibitem{Pisier}
G.~Pisier, \emph{Martingales with values in uniformly convex spaces},
Israel J. Math. \textbf{20} (1975), 326--350. \doi{10.1007/BF02760337}.

\bibitem{Notes}
G.~Pisier, \emph{Martingales in Banach spaces (in connection with type and
cotype)}, lecture notes, Institut Henri Poincar\'e, Paris, February 2011.
\url{https://webusers.imj-prg.fr/~gilles.pisier/ihp-pisier.pdf}.

\bibitem{Prus}
S.~Prus, \emph{Finite-dimensional decompositions of Banach spaces with
$(p,q)$-estimates}, Dissertationes Math. (Rozprawy Mat.) \textbf{263} (1987).

\bibitem{Schlumprecht}
Th.~Schlumprecht, \emph{Asymptotic properties of Banach spaces},
Proceedings of the International Congress of Mathematicians 2026,
Vol.~4, Invited Lectures (Sections 5--8), SIAM, 2026, 770--784.
\doi{10.1137/25M1799519}.

\bibitem{Zippin}
M.~Zippin, \emph{Banach spaces with separable duals},
Trans. Amer. Math. Soc. \textbf{310} (1988), 371--379.
\doi{10.1090/S0002-9947-1988-0965758-0}.

\end{thebibliography}
\end{document}